\PassOptionsToPackage{expansion=false}{microtype}

\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[paper=a4paper,textwidth=160mm,textheight=249mm,centering,headsep=14pt,footskip=24pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,enumitem,microtype,xcolor,tikz}
\definecolor{ink}{HTML}{173F57}
\definecolor{pine}{HTML}{006057}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=pine,urlcolor=ink,
 bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Kernels and counting for circuit packing below the corank},
 pdfsubject={Matroid theory and parameterized algorithms},pdfauthor={Lucas Wolff},pdflang={en}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\sm}{\smallsetminus}
\newcommand{\od}{\mathbin{\dot\cup}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\res}{\mathbin{|}}
\newcommand{\F}{\mathbb F}
\newcommand{\CC}{\mathcal C}
\newcommand{\DD}{\mathcal D}
\newcommand{\Opt}{\operatorname{Opt}}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\setlist[enumerate]{leftmargin=*,label={\textup{(\roman*)}},itemsep=3pt,topsep=4pt,parsep=0pt}
\newmarks\sectiontitles
\newcommand{\marksectiontitle}{\marks\sectiontitles{\thesection.\enspace\currentsectiontitle}}
\newcommand{\heading}[1]{\section{#1}\def\currentsectiontitle{#1}\marksectiontitle}
\newcommand{\subheading}[1]{\subsection{#1}\marksectiontitle}
\makeatletter
\def\ps@paper{%
 \def\@evenhead{\normalfont\small\thepage\hfil\scshape
  Circuit packing below the corank\hfil\hphantom{\thepage}}%
 \def\@oddhead{\normalfont\small\hphantom{\thepage}\hfil\scshape
  \firstmarks\sectiontitles\hfil\normalfont\thepage}%
 \let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\title{Kernels and counting for\\circuit packing below the corank}
\author{Lucas Wolff}
\date{}
\begin{document}
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\pagestyle{paper}
\raggedbottom
\begin{abstract}
The \emph{deficit} $d$ of a matroid is its corank minus the maximum
number of disjoint circuits. In polynomial time with an independence
oracle we can set aside at most $\lfloor7d/3\rfloor$ fundamental
circuits of any basis so that the rest are disjoint. The sharp
binary bound is $2d$.
At budget $k$ we can certify $d>k$ or contract to corank at most
$\lfloor10k/3\rfloor$ in general and $3k$ in binary, preserving $d$
and lifting any maximum packing. Quadratic sampling of the dual
matrix gives a polynomial kernel over every fixed finite field,
answering Zhou's binary kernel question. Deleting forced circuits
and adjusting the budget gives a bijection on maximum packings.
We find and count maximum packings in $O^*(6.49^d)$ bit time over $\F_2$,
$O^*(13.67^d)$ over $\F_3$ and $O^*((4q+4)^d)$ over each fixed
field of order $q\ge4$. The binary bound applies to bonds and cycles.
Their kernels have $O(k+1)$ vertices and $O(k+1)$ edges, respectively.
\end{abstract}
\maketitle

\heading{Introduction}\label{sec:intro}

How many disjoint circuits can a finite matroid $N$ on $E$ contain?
Each circuit is a minimal dependent set, so it uses an element
outside any fixed basis. Thus a \emph{packing}, an unordered family
of disjoint circuits, has size at most the corank. With $\pi(N)$ the
maximum size, write
\[
    R=|E|-r_N(E)\quad\text{and}\quad d=d(N)=R-\pi(N)
\]
for the corank and \emph{deficit}. We ask whether $d\le k$ for a
given integer $k\ge0$. Even at $k=0$ the packing can be arbitrarily
large. We allow loops and coloops. See Oxley
\cite[(1.8)]{Oxley} for the dual bound on loopless matroids and
Seymour \cite{Seymour} for the relation to circuit covers in
coloopless matroids.

A kernel produces an equivalent instance in polynomial time,
with size bounded in $k$ and budget at most $k$.
Zhou \cite[Theorem~1 and \S9]{Zhou} gave a binary matrix kernel with
$2^{O(4^k)}$ elements and asked for a single-exponential or polynomial
kernel. We obtain a polynomial kernel and, as suggested by Zhou,
compression over larger fields without extending the binary profile exchange.

Labels are explicit and budgets written in binary. We charge one
step per independence query. For matrices we count exact field
operations and zero tests, and over fixed finite fields we count
bits. All algorithms are deterministic. Recovery uses the input,
with choices recorded or recomputed. $O^*$ suppresses polynomial
factors in input length.

Each element outside a basis creates a unique \emph{fundamental
circuit} when added to it. Join two of these $R$ circuits if they
meet. A vertex cover of this \emph{conflict graph} tells us which
circuits to set aside to leave a packing. Our cover and corank bounds are
\[
 g(k)=
 \begin{cases}
  2k & \text{under a binary promise},\\
  \lfloor7k/3\rfloor & \text{in general},
 \end{cases}
 \qquad h_c(k)=g(k)+ck\quad(c=1,2).
\]

\begin{theorem}[Small minors]\label{thm:main}
In polynomial time with an independence oracle one can certify
$d>k$ or return a contraction minor $N'$ with
\[
           d(N')=d,\qquad \operatorname{corank}(N')\le h_1(k).
\]
Given a matrix over any field one can also ensure
$|E(N')|\le\binom{h_1(k)+1}{2}$. Any maximum packing of $N'$ yields
one of $N$ in polynomial time.
\end{theorem}

Here $h_1(k)$ is $\lfloor10k/3\rfloor$ in general and $3k$ in binary.
Over a fixed finite field the kernel uses at most
$\max\{3,\binom{h_1(k)+1}{2}\}$ columns including rejection, and
$O((k+1)^3)$ bits with implicit identity or $O((k+1)^4)$ in dense form.
Minors preserving the exact deficit require quadratic order in
columns in the worst case (\S\ref{sec:columns}).

\pagebreak[3]
\begin{theorem}[Exact counting]\label{thm:count}
Given a matrix for $N$ over a fixed field of order $q$, one can
compute $\pi(N)$, the number of maximum packings and one such
packing without knowing $d$. The algorithm has the following bit bounds.
\begin{center}
\upshape
\begin{tabular}{@{}ccc@{}}
\hline
Field order & Time & Space\\
\hline
$2$ & $O^*(6.49^d)$ & $O^*(2^{2.698d})$\\
$3$ & $O^*(13.67^d)$ & $O^*(3^{2.38d})$\\
$q\ge4$ & $O^*((4q+4)^d)$ & $O^*(q^d)$\\
\hline
\end{tabular}
\end{center}
For every $q$ one can instead use polynomial space and
$O^*((12q-4)^d)$ bit time.
\end{theorem}

\subsection*{Which circuits can be removed?}
By Zhou's count \cite[Lemma~3]{Zhou}, at most $d$ members of a
maximum packing can fail to be fundamental for a fixed basis.
We use a small cover to find disjoint fundamental circuits
without knowing a maximum packing. In the dual
$M=N^*$ their union has rank at least their number. The excess
rank measures how much they interact. An exchange bounds how many
an optimum can omit, even after specifying some that it uses.
Independent representatives in one or two copies of an auxiliary
matroid then identify circuits forced in every optimum.

Allow each packed circuit to grow into a union of circuits, keeping
these \emph{classes} disjoint. Families with $\pi(N)$ classes are
optimal. Order them by inclusion after matching classes. The minimal
optima are the maximum packings. Each maximal optimum describes
packings by a choice of one circuit per class. Descriptions can
overlap. In the uniform matroid $U_{1,5}$ two disjoint pairs lie
below two maximal optima, according to which pair gets the fifth label.

Let $r_0$ be the corank of the reduced packing matroid, hence the
rank of the dual matrix we sample. Quadratic sampling keeps at most
$\binom{r_0+1}{2}$ labels. The table gives the guarantees on
nonrejection, with $h_c=h_c(k)$.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lcccll@{}}
\hline
In $N$ & Copies & $r_0$ at most & Deficit & First step & After sampling\\
\hline
Contract & 1 & $h_1$ & $d$ & Recovery & Recovery\\
Contract & 2 & $h_2$ & $d$ & Full order & Maximal optima\\
Delete   & 1 & $h_1-s$ & $d-s$ & Full order & Maximal optima\\
\hline
\end{tabular}
\end{center}
Recovery lifts any reduced maximum packing, after repair if needed.
The other entries give an order isomorphism on optima or a bijection
on maximal optima. The raw budget is $k-s$, with $s=0$ for contraction
and a computed shift for deletion. For decision we may cap it at
the final corank.
In the last two rows sampling also bijects maximum packings over
$\F_2$. Over $\F_q$ use degree-$q$ monomials for this guarantee.

For counting we use deletion without sampling. At small corank
we count by the sum of linear forms, checking disjointness first
on a basis and then on all labels. At larger corank many fundamental
circuits must occur. We guess sets of them and correct for multiple
counts by inclusion--exclusion (\S\ref{sec:count}).

With an oracle we list the labelled maximal optima in
$2^{O(d\log(d+2))}(|E|+1)^{O(1)}$ time (\S\ref{sec:list}).
For $k\ge2$ the bond and cycle kernels have at most $3k+1$ vertices
and $9k-3$ edges respectively (\S\ref{sec:graphs}). We also prove
a sharp vertex-cover bound for bond packing. Section~\ref{sec:rules}
shows how large the instances left by Zhou's rules can be.

\section*{Methodology}
\marks\sectiontitles{Methodology}\nobreak
The author began a research programme in computational complexity with
GPT-6~Astra in September 2026, continuing with GPT-6.2~Astra in November
and GPT-6.3~Astra in December. The author helped shape the initial ideas
and later changes of direction, coordinated independent AI reviews and
worked on the clarity and coherence of the exposition.

GPT-6.3~Astra and Gemini~4~Neon helped develop and check proofs, review
sources and draft and revise the paper. The \href{https://github.com/LucBefpon/circuit-packing/tree/v1.0.0}{GitHub supplement}
contains Lean proofs of \eqref{eq:null} and height-one duality and finite
tests of reductions, counts and graph bounds. No proof relies on these tests.

This paper replaces the packing section of an earlier draft on rank
loss and progressive extensions. Both papers use the height-one
duality and a quadratic Deza--Frankl argument. The pairing example
in \S\ref{sec:list} specializes the other paper's circuit example.

\heading{Disjoint cyclic sets}\label{sec:families}

Write $r,\cl$ for rank and closure in $M=N^*$, of rank $R$.
Compute ranks greedily and use $r(X)=|X|-r_N(E)+r_N(E\sm X)$.
Specify oracle minors by deleted and contracted labels, evaluating
ranks via the input oracle. Contraction of $A$ gives rank
$r(X\cup A)-r(A)$ even for dependent $A$. Dualize a matrix by
taking a row basis of the orthogonal complement. Put
\begin{equation}\label{eq:null}
 \eta(C)=R-r(E\sm C)=|C|-r_N(C).
\end{equation}
The minimal sets $C$ of positive $\eta$ are the circuits of $N$,
or cocircuits of $M$. Their exteriors $E\sm C$ are hyperplanes.

A set is \emph{cyclic} in $N$ if each member lies in a circuit
within it. Equivalently, removing any member leaves the set's
rank unchanged. By \eqref{eq:null} this says that adding the member
to the complement raises rank in $M$. Thus cyclic sets have flat
complements, and conversely. Use families $\CC$ of disjoint nonempty
cyclic sets, allowing unused labels. Shrink a class to a circuit
by discarding labels while $\eta$ stays positive. Hence the maximum
class count is $\pi(N)$.

\subheading{Loss and order}
Let $p(X)=p_{\CC}(X)$ count the classes meeting $X$. This is
the rank of a direct sum of rank-one classes with unused labels as
loops. Flatness of all class exteriors is equivalent to
\begin{equation}\label{eq:quot}
 p_{\CC}(Y)-p_{\CC}(X)\le r(Y)-r(X)\qquad(X\subseteq Y).
\end{equation}
Indeed $p$ increases on adding $e\in C$ only from a subset of
the flat $E\sm C$, so $r$ increases too. Conversely test $E\sm C$
and one member of $C$. Hence $p$ is a matroid quotient
of $M$, with no linear realization required.

In particular the \emph{loss} $r-p$ is nondecreasing. On a restriction
$M\res Z$ take traces by intersecting classes with $Z$ and dropping
empty ones. Flats restrict to flats, so the result is feasible
with loss $r(Z)-p(Z)\le R-|\CC|$. The minimum loss on the
restriction is $d(N/(E\sm Z))$.

Use the weak order $\CC\le\DD$ if $p_{\CC}\le p_{\DD}$ on all
sets. Equivalently each used label stays used and no class of
$\DD$ meets two classes of $\CC$. Test singletons and pairs for
necessity. For sufficiency choose one label per class met within
a test set. They remain in distinct classes. At equal counts,
each class of $\CC$ thus lies in a distinct class of $\DD$.
Write $\Opt(M)$ for this order on optimal families. By shrinking,
its minimal elements are the maximum packings.

\subheading{Finding disjoint fundamental circuits}
Fix a basis $D$ of $M$. For $i\in D$ put
\[
              G_i=E\sm\cl(D\sm\{i\}).
\]
This fundamental cocircuit of $M$ is the fundamental circuit of
$i$ for the complementary basis of $N$. Join $i,j$ in the
\emph{conflict graph} on $D$ if $G_i$ and $G_j$ meet. We extend
Zhou's count and conflict graph \cite[Lemmas~3 and~5]{Zhou} to
cyclic classes.

Every class meets $D$. A trace $\{i\}$ forces the class to be
$G_i$, since its exterior is a proper flat containing $D\sm\{i\}$.
For $u$ unused basis labels and nonempty traces of sizes
$a_1,\ldots,a_t$, the loss is $R-t=u+\sum_j(a_j-1)$.
Thus at most $2(R-t)$ basis labels are unused or in traces of size
at least two. They cover every conflict, since singleton traces give
disjoint $G_i$. In particular a cover of size at most $2d$ exists.
Conversely the complement of any cover indexes a packing, so every
cover has size at least $d$.

\subheading{Polynomial covers}\label{sec:cover}
For each label $x$ call $H_x=\{i\in D:x\in G_i\}$ an
\emph{incidence}. It induces a clique. A cover must leave at most
one position of each incidence uncovered, and this suffices.

\begin{lemma}\label{lem:cover}
On every dual basis we can find a conflict cover of size at most
$\lfloor7d/3\rfloor$ in polynomial time, or at most $2d$ under a
binary promise, without knowing $d$. The latter bound is best
possible even for minimum covers.
\end{lemma}
\begin{proof}
Find $E\sm D$ greedily if needed. For $x\notin D$, membership
$i\in H_x$ is tested by exchanging $x$ for $i$ in $E\sm D$.
Thus $O(n+nR)$ independence queries suffice on $n$ labels.
All subsequent choices use only this table.

For analysis fix the basis traces $\mathcal T$ of a maximum
\emph{circuit packing}. Two facts govern the proof.
\begin{enumerate}
\item Each incidence meets at most one trace in exactly one position.
Indeed, for $x\notin D$ the set $H_x\cup\{x\}$ is a circuit of
$M$. It cannot meet a class just once, by flatness of the exterior.
Thus a single intersection on $H_x$ forces that class to contain $x$.
\item In binary, each incidence meets at most one trace
in an \emph{odd} number of positions. In coordinates on $D$, the
column of $x$ is the indicator of $H_x$. Each packed cocircuit of
$M$ is the support of a form vanishing on its exterior hyperplane.
The coefficients are the indicators of the trace. An odd intersection
means the form is nonzero on $x$, possible for at most one member.
\end{enumerate}
In particular the table itself represents $M$ under the binary
promise. The parity argument needs circuits. In binary $M=U_{4,5}$
with basis $a,b,c,e$ and their sum $x$, the optimal cyclic classes
$\{a,b,c\},\{e,x\}$ both meet $H_x$ oddly.

\step{Paying for a set of positions}
Start at $V=D$. Throughout, ignore incidences of size at most one.
A position in $S\subseteq V$ is \emph{private} if no incidence
through it meets $V\sm S$.

To retire $S$ take it for the cover,
sometimes omitting one private position. Remove $S$ from $V$
and project every incidence to the remainder. No uncovered
conflict involves a retired position.

Discard every trace touching $S$, leaving its remaining positions
unused. Surviving traces keep their intersections with the projected
incidences. If $m=|S|$ and $r_S$ traces are discarded, then
the remaining loss
$\delta=|V|-|\mathcal T|$, initially $d$, drops by $m-r_S$.
By (i) an incidence of size $m$ touches at most $\lceil m/2\rceil$
traces. Likewise, when growing a union of incidences, one adding
$2j$ fresh positions touches at most $j$ new traces, as all but
at most one of these need two fresh positions.

\step{Odd incidences}
Suppose all current incidences are odd and (ii) holds.
We show how to finish at cost at most $2\delta$. For analysis,
complete the traces to a partition by putting all unused positions
in one extra part if necessary. This only decreases $\delta$.
It preserves (ii) since on each incidence the unused count is odd
exactly when no trace meets it oddly.

Start $S$ at any remaining incidence. While a crossing incidence
meets $S$ oddly, adjoin it to $S$. Each enlargement adds a positive
even number of positions. Retire $S$, omitting one private position
if possible. All crossing incidences now project to odd sets.
Complete the partition again and repeat until no incidence remains.

By the bounds on new parts, $r_S\le(m+1)/2$, so twice the drop
pays for $m-1$ positions. Only equality with no private position
needs attention. If all touched parts were contained in $S$, one
would be a singleton. A crossing incidence through it meets $S$
evenly, hence meets another internal part oddly, contradicting (ii).
Thus a touched part continues outside. Discarding it leaves an
unused position. Completing the partition saves another unit of
$\delta$, paying the full cost.

\step{Choosing the rule}
In binary first retire even incidences whole while possible,
at cost at most twice the drop by (i). The odd procedure now
gives the $2d$ bound. In general we first reduce to triples as
proved in Appendix~\ref{app:cover}. On triples (i) implies (ii),
so the same finish works. Every retirement or growth uses fresh
positions, and all tests are polynomial scans.

Finally $M=U_{3,4}$ has a triangle of conflicts on every basis
and $d=1$, since $N=U_{1,4}$ packs two pairs. Direct sums force
$2d$ positions on every basis for every positive $d$.
\end{proof}

This optimal worst-case bound need not give a minimum cover on
the chosen basis. With binary unit columns $a,b,c$ and extras
$a+b,a+c$, the even rule takes two positions and $a$ alone
covers. Appendix~\ref{app:cover} gives a ternary failure of the
binary rule. These examples concern conflict covers only.

\subheading{Excess rank}
For any vertex cover $B$ of size $b$ put $I=D\sm B$. The disjoint
\emph{groups} $G_i$, $i\in I$, partition $E\sm\cl(B)$. Indeed
the fundamental circuit of a nonbasis label in $M$ contains $i$
exactly when the label lies in $G_i$, hence meets $I$ at most
once. Thus in $M/B$ the groups are parallel classes represented
by the basis $I$. In $M$ each member of $G_i$ adds one rank over
any set disjoint from $G_i$, by its hyperplane exterior.

For $S\subseteq I$ put
\begin{equation}\label{eq:rho}
 X_S=\bigcup_{i\in S}G_i,\qquad
 \rho(S)=r(X_S)-|S|=r_{M/I}(X_S\sm I)\le b.
\end{equation}
Indeed $S\subseteq X_S$ and $I\sm S$ adds its full size over $X_S$.
Thus $\rho$ is nondecreasing, integral and submodular.
This specializes the component excess in \cite[(8)--(9)]{Wolff}
to groups of rank one over $B$. If $i\notin S$ and
$\rho(S\cup\{i\})=\rho(S)$, then
\begin{equation}\label{eq:gain}
 r(Y\cup G_i)=r(Y)+1
       \qquad (X_S\subseteq Y\subseteq E\sm G_i).
\end{equation}
Indeed the gain is nonincreasing and one at both endpoints. For
any $L\subseteq I$ the restriction to $Z=\cl(B)\cup X_L$ has
basis $B\cup L$.
The groups indexed by $L$ are still its fundamental cocircuits
and their excesses are unchanged.

\heading{Reducing the corank}\label{sec:rank}

Call $i\in I$ \emph{good} if $G_i$ is a whole class of the
current family, and \emph{bad} otherwise. The first estimate below
bounds how many groups we keep. The second lets us decide which.

\begin{lemma}[Loss and exchange]\label{lem:exchange}
In an optimum let $P$ be any set of good indices and $J$ any set
of bad indices. Then
\begin{equation}\label{eq:local}
       \rho(P)+|J|\le d,\qquad
       |J|\le \rho(P\cup J)-\rho(P).
\end{equation}
In polynomial time one can make all of $P\cup J$ good, losing at
most $\rho(P\cup J)-\rho(P)-|J|$ classes.
\end{lemma}
\begin{proof}
Every class meets $H=E\sm X_J$. Otherwise its flat exterior
contains $B$, so by parallelism in $M/B$ the class is a union of
groups in $J$. A single group would be good, while several could
be split into separate classes, contradicting optimality. Thus
$p(H)=\pi(N)$ and $H$ has basis $D\sm J$. Comparing losses gives
\[
       \rho(P)=r(X_P)-p(X_P)\le r(H)-p(H)=d-|J|.
\]

Process $J$ in any order. Keep $S$, consisting of $P$ and the
processed indices, good. Require every other class to meet the
\emph{fixed} set $H$, allowing intermediate families to be suboptimal.
At the next $i$ put $a=\rho(S\cup\{i\})-\rho(S)$. Let $t$ classes
meet $G_i$, let $Y$ be their union and put $W=E\sm(Y\cup G_i)$.
Thus $W$ contains $X_S$ and excludes even the unused members of
$G_i$. For the current rank $p$,
\begin{align*}
 t&=p(W\cup G_i)-p(W)\le r(W\cup G_i)-r(W)\\
  &\le r(X_S\cup G_i)-r(X_S)=1+a .
\end{align*}
Replacing these $t$ classes by $G_i$ gains at least $1-a$ classes
unless $t=1+a$. In that case we need one more class.

Each removed class met $H$ and missed $W$, so \eqref{eq:quot}
before replacement gives $r(W\cup H)\ge r(W)+t$. As $W\cup H$
misses $G_i$,
\[
 r(W\cup H\cup G_i)\ge r(W)+t+1>r(W\cup G_i).
\]
Thus $E\sm\cl(W\cup G_i)$ meets $H$. Add it as a class. It lies
in $Y\sm G_i$, disjoint from the current classes, and brings the
gain to $2-t=1-a$. The invariant persists in both cases.

The guaranteed gains sum to $|J|-\rho(P\cup J)+\rho(P)$. The
initial family was optimal, so this sum is nonpositive.
\end{proof}

The second inequality fails for the empty family in the free
one-element matroid $M$ with $B=\varnothing$. Its only group
is bad with zero excess. Equality occurs in $M=U_{2,3}$ with
$|B|=|I|=1$, single class $E$ and $J=I$.

\subheading{Selecting groups}
An unsuccessful search for independent representatives will certify
zero marginal excess for all omissions over a single set $T$.

\begin{lemma}\label{lem:select}
For $c\in\{1,2\}$ one can find $T\subseteq L\subseteq I$ in polynomial
time such that, writing $O=I\sm L$,
\begin{equation}\label{eq:tight}
  |A|\le c\rho(A)\quad(A\subseteq L),\qquad
  |T|=c\rho(T)=c\rho(T\cup O).
\end{equation}
The subset inequalities imply $|L|\le cd$. For the returned $L$
the search gives the least such $T$ under inclusion.
\end{lemma}
\begin{proof}
Partition $I=P\od J$ by goodness in any full optimum.
By \eqref{eq:local},
\[
 |L|\le c\rho(L\cap P)+|J|\le c(d-|J|)+|J|\le cd .
\]
In the direct sum of $c$ copies of $M/I$ let $A_i$ consist of
the copies of $G_i\sm I$. These sets are disjoint, possibly empty.
A union indexed by $A$ has rank $c\rho(A)$. Thus the subset
inequalities are Rado's criterion for independent representatives
\cite{Rado} (see \cite[Corollary~41.1c]{Schrijver}).
We intersect the direct sum with the partition matroid
allowing one choice per index. For the partition and intersection
framework see \cite{Edmonds65,Edmonds70,EF} and
\cite[Chs.~41--42]{Schrijver}. We specialize the augmenting path
method of Aigner and Dowling \cite{AD} and Lawler \cite{Lawler}
(see \cite[\S41.2]{Schrijver}) and prove the failure certificate below.

Maintain independent representatives $x_j\in A_j$ for $j\in L$,
initially none. Search from \emph{all} unrepresented indices.
At a reached $i$ inspect each \emph{unselected} $y\in A_i$.
If $y$ can be added independently, the search can finish at $i$.
Otherwise draw an arc from $i$ to the owner of each representative
in the fundamental circuit of $y$, recording $y$ on the arc.

On a shortest successful path, add the final element, then work
backwards. For each arc $i\to j$ replace $x_j$ by the recorded
member of $A_i$. Its original circuit is still present when needed.
A member removed farther down the path would have given a shortcut.
Removing $x_j$ therefore breaks the unique circuit, preserving
independence. We end with one more index represented and one
representative per index in the new $L$. There are at most $|I|$
augmentations. Independence tests in each copy just adjoin $I$.

At failure let $T$ consist of the reached represented indices.
Each reached unselected candidate has its entire circuit among
itself and representatives of $T$. Thus these representatives
span all candidates of $T\cup O$, giving
the equalities in \eqref{eq:tight}. Independence gives the
inequalities. Moreover $T$ is the \emph{least} such witness for
this $L$. For any other $T'$ satisfying the equalities its
representatives span all candidates of $T'\cup O$, so no arc
can leave $T'\cup O$.
\end{proof}

\begin{proposition}[Contraction and deletion]\label{prop:rank}
For any cover $B$ use $L,T,O$ from the search in
Lemma~\ref{lem:select}.
Put $Z=E\sm X_O$ and $s=\rho(O)$. Every full optimum contains
the omitted groups as classes. Both minors below have packing
number $\pi(N)-|O|$.
\begin{enumerate}
\item Contracting $X_O$ in $N$ gives dual $M\res Z$ of rank
$b+|L|$ and preserves $d$. Trace embeds $\Opt(M)$ into
$\Opt(M\res Z)$. For $c=2$ it is an isomorphism. For $c=1$
any restricted optimum can be repaired in polynomial time
to one that extends.
\item Deleting $X_O$ in $N$ gives dual $M/X_O$ of rank $b+|L|-s$
and deficit $d-s$ on the packing side. Removing the omitted
classes is an order isomorphism $\Opt(M)\to\Opt(M/X_O)$.
\end{enumerate}
\end{proposition}
\begin{proof}
\step{Forced classes}
In a full optimum split $T\cup O=P\od J$ into good and bad indices.
The local bound and \eqref{eq:tight} give
\[
 |J|\le\rho(T\cup O)-\rho(P)
 \le \rho(T)-\rho(P\cap T)
 \le \frac{|T|-|P\cap T|}{c}=\frac{|J\cap T|}{c}.
\]
Thus $O$ is good, and for $c=2$ so is $T$.
For $c=1$ equality throughout gives
$|P\cap T|=\rho(P\cap T)=\rho((P\cap T)\cup O)$.
By minimality of $T$ this forces $P\cap T=T$.

\step{Contraction}
The set $Z=\cl(B)\cup X_L$ has basis $B\cup L$, with unchanged
groups in $L$. Now split $T=P\od J$ by goodness in any optimum
on $M\res Z$. For $\Delta=\rho(T)-\rho(P)$ we get
\[
           c\Delta=|T|-c\rho(P)\le |J|\le\Delta .
\]
For two copies $J$ is empty. For one, Lemma~\ref{lem:exchange}
makes all of $T$ good at no net loss.

Append the omitted groups. Those in $T\cup O$ have hyperplane
exteriors in $M$. For any other class $C$ its exterior $Z\sm C$
contains $X_T$. Write $Y$ for the current exterior as we append
groups. Each next $G_i$ has zero marginal excess over $T$ by
\eqref{eq:tight}, so gains one rank over both $Y$ and $Y\cup\{e\}$
for every $e\in C$ by \eqref{eq:gain}. The gain of $e$ remains
one, proving flatness.

Trace removes $|O|$ classes from a full optimum, and we extended
a restricted optimum by that many. Hence the packing number and
rank both fall by $|O|$ on restriction. Appending fixed classes preserves
and reflects the order. The image consists exactly of the restricted
optima with $T$ good. It is closed downwards since the $G_i$ for
$i\in T$ are circuits on the packing side. In particular maximum
packings inject even for one copy.

\step{Deletion}
The cyclic sets of $N\sm X_O$ are exactly those of $N$ avoiding
$X_O$, since deletion keeps precisely the circuits avoiding $X_O$.
Thus any residual family admits the omitted classes. Removal and
appending are inverse on optima and preserve the order. The dual
rank falls by $r(X_O)=|O|+s$, proving (ii).
\end{proof}

\subheading{The polynomial reduction}\label{sec:guards}
Use Lemma~\ref{lem:cover} and then Lemma~\ref{lem:select}.
Reject if $b>g(k)$ or $|L|>ck$, since either certifies $d>k$.
Otherwise contraction gives corank at most $h_c(k)$ even on
a no-instance and leaves the raw budget at $k$.
One-copy deletion gives corank at most $h_1(k)-s$ and raw budget
$k-s$, since $0\le s=\rho(O)\le\rho(T)=|T|\le|L|\le k$.
In particular $h_2(k)=\lfloor13k/3\rfloor$ in general and $4k$
in binary. For optimization omit both tests. Only the size analysis
uses the actual deficit $d$ in place of $k$. To recover one packing,
repair if needed, append and shrink. Under an order isomorphism
the minimal elements correspond, so appending alone suffices.

\begin{example}\label{ex:theta}\marksectiontitle
Let $M$ be the cycle matroid of $K_{2,m}$, with $m\ge3$ paths
of length two between two terminals. We pack bonds, the minimal
nonempty cuts. Separating the terminals uses every path, so the
smallest cuts are precisely the paths. They form the unique
optimum and $d=(m+1)-m=1$.

Take both edges of the first path as $B$ and one per other path
as $I$, giving a spanning tree. Each nontrivial incidence consists
of $B$ and one private position. Starting at any such triple
gives this cover. The other paths are the groups. Any $t>0$ have
rank $t+1$, so one copy keeps just one. For $m=3$ restriction gives a four-cycle
with three optimal pairings. Only one extends unchanged
(Figure~\ref{fig:pairings}). Contracting the dotted path in $M$
instead gives two parallel pairs in direct sum, with a unique optimum
and loss zero. For $m=4$ the two omitted paths have \emph{joint}
shift one, although each alone has excess one.
\end{example}

\step{Why both tests and the shift matter}
At $k=1$ take a binary dual basis with two units $x,y$ and
$c$ private units per direction $x,y$. Add $x+y$ and, for each
private unit, its sum with its direction. Taking the incidence
$\{x,y\}$ is a legal even step and finishes the cover. Every private
group gets a representative, using different copies within each
direction. Thus $b=2$ passes but $|L|=2c>c$, and $d=2$ by
the retention and cover bounds.

At $k=2$ take the direct sum of the cycle matroids of $K_{2,3}$
with a direct terminal edge added, and $K_4$. In the first use
the same tree and cover as above, now witnessed by the direct
edge. The three paths still pack and the deficit is one. In $K_4$
use a spanning path and cover its first two edges, also an even
incidence. Every two nonempty cuts meet, giving deficit two,
and the remaining group has positive excess. With one copy the
two components give $(b,|L|,s)=(2,1,1),(2,1,0)$. Both tests pass.
Deletion changes the deficit from three to two. Leaving the
budget at two would accept falsely.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,
  every node/.style={font=\small},line cap=round,
  first/.style={draw=ink,line width=1.2pt},
  second/.style={draw=pine,line width=1.2pt,dash pattern=on 3pt off 2pt},
  third/.style={draw=brown!80!black,line width=1.6pt,dash pattern=on 0pt off 3pt}]
  \foreach \shift/\tl/\tr/\bl/\br/\name in
    {0/first/first/second/second/{Full graph},
     39/first/first/second/second/{Extends},
     74/first/second/first/second/{Fails},
     109/first/second/second/first/{Fails}} {
    \begin{scope}[xshift=\shift mm]
      \draw[\tl] (-12,0)--(0,8);
      \draw[\tr] (0,8)--(12,0);
      \draw[\bl] (-12,0)--(0,-8);
      \draw[\br] (0,-8)--(12,0);
      \ifnum\shift=0
        \draw[third] (-12,0)--(12,0);
        \fill (0,0) circle (1.85pt);
      \fi
      \foreach \point in {(-12,0),(12,0),(0,8),(0,-8)}
        \fill \point circle (1.85pt);
      \node at (0,-13) {\name};
    \end{scope}
  }
  \draw[->,ink] (15,0)--(24,0);
\end{tikzpicture}
\caption{Each line style marks a bond. Of the three maximum packings
after deleting the dotted path, only the first extends unchanged.}
\label{fig:pairings}
\end{figure}

\heading{Counting maximum packings}\label{sec:count}

We start with a direct $O^*(q^{3d})$ algorithm. Its table supplies
a base case for a faster recursion. Neither algorithm needs sampling.

\subheading{A cover without a budget}
In binary use Lemma~\ref{lem:cover}. In general use Zhou's search
\cite[Lemma~5]{Zhou}. For $j=0,1,\ldots$ seek a cover of size
at most $2j$, branching on which endpoint of an uncovered edge
to take. A cover guides a branch, so by \S\ref{sec:families} the
first success comes by $j=d$, in total time $O^*(4^d)$.
Use one-copy deletion in Proposition~\ref{prop:rank} with the
resulting cover, \emph{without budget tests}. The residual corank is
\begin{equation}\label{eq:residual}
           h=b+|L|-s\le 3d-s .
\end{equation}

Even on binary input the search can give $j<s$. Take a dual basis $x,y,u_1,u_2,u_3$ and add all
$u_i+v$ for $0\ne v\in\langle x,y\rangle$. The three conflict
triangles share the edge $xy$, so $j=1$ and the cover is
$\{x,y\}$. Every nonempty set of the three remaining groups has excess two.
So $|L|=2$ and $s=2=d$ by the retention and cover bounds.

\subheading{Two support sizes}
Let the dual columns $x_e$ on $n$ labels span a space of dimension
$h$ over $\F_q$. Identify each linear form on this span with its
values $v\in\F_q^h$ on an ordered column basis. Put
\[
 S(v)=\{e:v(x_e)\ne0\},\qquad
 W(v)=|S(v)|,\qquad w(v)=|\{i:v_i\ne0\}|.
\]
The minimal nonempty supports are the cocircuits. A nonzero form
gives one exactly when the columns in its kernel have rank $h-1$.
Otherwise extend their span by columns to a hyperplane to get a
smaller nonempty support. Every matroid hyperplane arises this way
by taking its span as kernel, which fixes the form up to scaling.
Let $K$ contain one form per cocircuit, normalized to first nonzero
basis value one.

Zhou \cite[\S5]{Zhou} enumerates binary cycle-space vectors. Here
we index a packing by the sum $u$ of its normalized forms.
Disjointness makes $S(u)$ the union of the packed circuits, and
each summand $v$ is a partial assignment of the \emph{values} of
$u$ on the basis, in the order
\[
              v\preceq u\quad\Longleftrightarrow\quad
              v_i\in\{0,u_i\}\quad\text{for all }i.
\]
We adapt ranked M\"obius inversion and covering products
\cite[preprint, \S\S2.2--2.5]{BHKK}. Compare counting ordered disjoint
set tuples in time exponential in the universe size
\cite[Proposition~5]{BHK}. Our basis can be much smaller than
the universe of labels.

\subheading{The coefficient}
Use $t$ to count forms. Count nonzero entries with multiplicity,
using $z$ on the basis and $x$ on all labels. Over the integers form
\[
 P_a=\prod_{\substack{v\in K\\ v\preceq a}}
            (1+t z^{w(v)} x^{W(v)}),\qquad
 Q_u=\sum_{a\preceq u}(-1)^{w(u)-w(a)} P_a .
\]
The number of size-$m$ packings with sum $u$ is
\begin{equation}\label{eq:count}
             C(u,m)=[t^m z^{w(u)} x^{W(u)}]\,Q_u .
\end{equation}
Indeed expanding $P_a$ chooses an unordered subset of forms, once
each even when weights coincide. Fix a choice compatible with $u$.
At each unused nonzero position of $u$, $a$ can independently
agree with $u$ or be zero. These contributions cancel in $Q_u$.
Thus the choice survives exactly once if it covers every nonzero
position and vanishes otherwise.

Now $z$-degree $w(u)$ requires each such position to be used just
once. The forms then sum to $u$ on the basis and hence everywhere.
A label with $\ell$ nonzero summands contributes $\ell$ to
$\sum_v W(v)$ and at most one to $W(u)$. Its contribution to the
difference is nonnegative, positive precisely for $\ell\ge2$,
even without cancellation in the field. Thus $x$-degree $W(u)$ enforces
disjointness on \emph{all} labels. Conversely each packing passes
at its unique sum. Only the empty packing contributes at zero,
once, including for $h=0$.

Both tests matter. On binary columns $e_1,e_2,e_3,e_4,e_1+e_2+e_3$,
forms $1000$ and $0100$ pass the basis test at $1100$ but share the
last label. Forms $1100$ and $1010$ cover $1110$ with total label
weight four, exactly $W(1110)$, but use position one twice.
Both products survive the degree caps below.

\subheading{Computing all entries}
Start at $u$ with its factor if $u\in K$, and with one otherwise.
For each coordinate $i$ in turn, at every $u$ with $u_i\ne0$
multiply by the entry obtained by zeroing that coordinate.
The latter entry stays fixed during the pass. Inductively the
product uses all $v\in K$ below $u$ on processed coordinates
and equal to $u$ elsewhere. Indeed the two factor sets are
disjoint by coordinate $i$. This gives $P$. Repeat the passes
with subtraction. Expanding the differences gives $Q$.

Truncate at degrees $(h,h,n)$ in $(t,z,x)$. A packing uses at
most $h$ forms and discarded terms cannot return to these degrees.
Each of $q^h$ entries requires a polynomial-time rank and support
test and at most $(h+1)^2(n+1)$ signed integer slots. Before
inversion each coefficient counts choices of up to $h$ factors
from a pool of size at most $q^h$, so is at most $(h+1)q^{h^2}$. Partial
differences cost a factor of at most $2^h$ in absolute value.
Thus intermediate integers and final sums have polynomial bit
length. Counts are never reduced modulo the characteristic.

There are $O((h+1)q^h)$ polynomial operations. For sequential
access sort by the other coordinates, then by coordinate $i$
with zero first, and scan each block. This costs polynomial
overhead per record, giving $O^*(q^h)$ bit time and space.

\subheading{Recovery and the direct bound}
Start with a positive entry $C(u,m)$ of largest size $m=m_*$.
While $m>0$, $u$ has a first nonzero position $i$. Each counted
packing uses that basis label in exactly one circuit. Removing it
leaves a positive entry $C(a,m-1)$ with $v=u-a\in K$, $v_i=u_i$
and $S(v)\cap S(a)=\varnothing$.

Scan the table for any such entry. \emph{Any} packing at the remainder
fits since it occupies precisely $S(a)$. Output $S(v)$ and
continue at $(a,m-1)$. Test $v$ directly in polynomial time
per record, for at most $h$ scans.

Append the omitted groups. By Proposition~\ref{prop:rank}(ii),
\[
       \pi(N)=|O|+m_*,\qquad d=s+h-m_*,\qquad
       \#\{\text{maximum packings of }N\}=\sum_u C(u,m_*).
\]
By \eqref{eq:residual} the total cost is
$O^*(4^d+q^h)\subseteq O^*(q^{3d})$ since $q\ge2$.

The table counts \emph{all sizes on the residual input}. In
Example~\ref{ex:theta} for $m=3$, each of the eight choices of
one edge per path is a bond. Deleting one forced circuit in $N$
loses all eight single-bond packings, even with optional reinsertion.

\subheading{Recursion on singleton traces}\label{sec:recursive}
Work at budget $k$ with current dual rank $h$. Call $h$ minus
a packing's size its deficit and write $\delta$ for the minimum. A call must fail exactly when $\delta>k$, and
otherwise return $\delta$, the number of maximum packings and one
witness. We allow slack. Try root budgets from zero to first
success, necessarily at $d\le |E|$.

\step{Preprocessing}
Fix an ordered dual basis. Use Lemma~\ref{lem:cover}, failing if
$b>g(k)$. Run the one-copy selection on its complement. In
\emph{every} selection fail if $|L|>k$. If $O\ne\varnothing$,
delete $X_O$ in $N$ and restart on the minor with budget
$k-\rho(O)$ and a fresh basis. Propagate failure. On success add
back $\rho(O)$ to the deficit and append the forced groups, keeping
the count. This is correct by \S\ref{sec:guards}, since any
independent set in the conflict graph is the complement of a cover.
The shift is in $[0,k]$ and even at shift zero the rank drops.

Otherwise $h\le\lfloor10k/3\rfloor$, even on a no-instance.
Apply the same selection and tests to \emph{every maximal}
independent set. To enumerate them take the closed neighbourhood
of a minimum-degree vertex. In one branch per member, choose it
and remove it and its neighbours. Stop at the empty graph.
Every maximal set meets the neighbourhood. Choosing a member of
the set there leaves the rest maximal. Conversely every output is
independent and dominating. A neighbourhood of size $m$ gives
$m$ branches removing at least $m$ vertices each. Since
$m^3\le3^m$ for positive integers $m$, induction gives at most
$3^{h/3}$ leaves including repeats (compare \cite[Theorem~1]{MM}).

If no test acts, extending to a maximal set and applying
\eqref{eq:tight} gives
\begin{equation}\label{eq:stable}
      |S|\le k,\qquad \rho(S)\ge |S|
      \qquad\text{for every independent set }S .
\end{equation}
If $\delta\le k$, each maximum has at least $h-2k$ singleton
traces by \S\ref{sec:families}, and their positions are independent.
We may now fail if $h>3k$. This leaves only rank zero at $k=0$.

\step{Direct leaves}
For the time bounds in Theorem~\ref{thm:count} put
\[
       a=\begin{cases}
       349/500 & q=2,\\
       19/50 & q=3,\\
       11/(8q) & q\ge4 .
       \end{cases}
\]
When $h\le(2+a)k$, solve directly. For $q=2,3$ use the full
table \eqref{eq:count}. For larger fields try sizes $h-g$ for
$0\le g\le\min(k,h)$, stopping at the first successful size.
Each form has a unique first nonzero position, its \emph{pivot}.
Guess the $g$ nonpivots, including any unused positions. This
leaves only $g$ free coordinates per form and gives total time
\begin{equation}\label{eq:pivotcost}
          O^*\left(\sum_{g=0}^{\min(k,h)}\binom hg q^g\right)
\end{equation}
and $O^*(q^k)$ space (Appendix~\ref{app:cost}). In either method
fail if no packing has size at least $h-k$. For polynomial space
use the pivot method at \emph{all} orders, replacing $q$ by
$Q=3q-2$ in \eqref{eq:pivotcost} and taking $a=11/(8Q)$.

\step{Conditional optima}
Otherwise $t=h-2k$ satisfies $ak<t\le k$. Preprocessing can revisit
a set. For counting, generate each independent set $S$ exactly once
by growing strictly increasing lists on the same basis. For
\[
      \ell=|S|\ge t,\qquad r_S=\rho(S)\le k,
\]
call the algorithm on $N\sm X_S$ at budget $k-r_S$. Its dual
rank is $h-\ell-r_S$. Appending the guessed groups bijects child packings with
parent packings containing them. A successful child, with deficit
$\delta_S$ and count $m_S$, gives the conditional minimum
$b_S=r_S+\delta_S\le k$. It may exceed the global minimum.

Conversely, when $\delta\le k$, fix a maximum and let $J$ index
its singleton traces. For every $S\subseteq J$ of size at least
$t$, removing those groups leaves a packing of deficit
$\delta-r_S\ge0$ in the child. It is optimal since any improvement
extends. Thus each such $S$ passes the filter and succeeds with
$b_S=\delta$. Since $|J|\ge t$, failure of all branches entails
failure of the call. Otherwise $\delta=\min b_S$, and any
minimizing branch supplies a witness by appending.

\step{Multiplicity}
At this minimum $m_S$ counts precisely the maxima containing
the guessed groups. Return the signed sum
\begin{equation}\label{eq:sieve}
       \sum_{S:\ b_S=\delta}(-1)^{\ell-t}
          \binom{\ell-1}{t-1}m_S .
\end{equation}
Indeed the weight equals $\sum_{i=t}^\ell(-1)^{\ell-i}\binom\ell i$
by Pascal's rule. A maximum with $j=|J|$ contributes
\[
 \sum_{\ell=t}^j\binom j\ell (-1)^{\ell-t}\binom{\ell-1}{t-1}
 =\sum_{i=t}^j\binom ji(1-1)^{j-i}=1.
\]
On improvement replace the witness and start the sum with this
term. Add ties. Signs affect only the total, which can temporarily
be negative. This proves correctness by induction on rank. Appendix~\ref{app:cost}
bounds the work including failed calls, completing the proof of
Theorem~\ref{thm:count}.

Take binary $M=U_{3,4}^{\oplus3}\oplus U_{2,3}$. Each block
gives a conflict clique, each group has excess one and excess
adds across blocks. At $k=d=4$ the tests leave $h=11$ and $t=3$.
Each four-element block has three pairings, each with one
singleton trace. In the last block one of the three pairs has
none. Hence 27 maxima have three singleton traces and 54 have
four. Adding branch counts gives $27+5\cdot54=297$. The sieve
gives $243-3\cdot54=81$.

\heading{Reducing the number of elements}\label{sec:columns}

A rank bound still allows many labels. Let $M$ be the current dual,
of rank $r_0$ on $E$. We seek a sample $V\subseteq E$ testing
coverage by any two flats $F_1,F_2$ of $M$,
\begin{equation}\label{eq:two}
              V\subseteq F_1\cup F_2\quad\Longrightarrow\quad
              E=F_1\cup F_2 .
\end{equation}
This suffices to lift disjoint classes. Taking the same flat twice
shows that $V$ spans.

\begin{lemma}\label{lem:lift}
Under \eqref{eq:two}, $M\res V$ preserves the optimum loss.
The maximal elements of $\Opt(M)$ and $\Opt(M\res V)$ correspond
bijectively by restriction and the classwise lift
\begin{equation}\label{eq:lift}
                 C\longmapsto \widehat C=E\sm\cl_M(V\sm C).
\end{equation}
\end{lemma}
\begin{proof}
The lift has trace $C$ by flatness on $V$. Disjoint classes have
exteriors covering $V$, so their lifted exteriors cover $E$ and
the lifts are disjoint. Conversely every full class meets $V$ by
spanning and lies in the lift of its trace by exterior flatness.
Class counts and total rank agree, giving equal optimum losses.

Both maps preserve order by inclusion. A maximal full optimum
equals the lift of its trace. Any strict improvement of the trace
lifts to a strict improvement upstairs. Conversely an optimum
dominating the lift of a maximal trace has that same trace, hence
is dominated by the lift.
\end{proof}

\subheading{Columns over a field}
In coordinates on the column span of $M$, replace each column
$x_e$ by $z_e=(x_{ie}x_{je})_{1\le i\le j\le r_0}$. Let $V$ index
a basis of the $z_e$. This is polynomial evaluation as in Wahlstr\"om
\cite[preprint, Lemma~3]{Wahlstrom}, with the homogeneous quadratic bound
of Deza and Frankl \cite[Theorem~1]{DF}.

If $e$ lies outside two flats, choose for each a linear form
vanishing there and nonzero on $x_e$. The product acts linearly
on $z_e$ in every characteristic, so must be nonzero at a selected
label. This proves \eqref{eq:two}. Retain the \emph{original}
columns at these labels, at most $\binom{r_0+1}{2}$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Use one-copy contraction and, for matrices, the quadratic sample.
Both restrictions in $M$ are contractions in $N$. Lift a maximum
packing by \eqref{eq:lift} if sampled, repair and extend by
Proposition~\ref{prop:rank}, then shrink. All steps are polynomial.
\end{proof}

For two-copy contraction or one-copy deletion, Lemma~\ref{lem:lift}
composes with an order isomorphism. Thus maximal optima correspond,
with at most $\binom{h_2(k)+1}{2}$ or $\binom{h_1(k)-s+1}{2}$
labels respectively. Under a binary promise the incidence table
supplies a matrix even with oracle access alone. In the order of
the three rows in \S\ref{sec:intro} the binary bounds are
$\binom{3k+1}{2}$, $\binom{4k+1}{2}$ and $\binom{3k-s+1}{2}$.

\step{Decision encoding}
The raw budget is $k-s$, with $s=0$ for contraction and
$s=\rho(O)$ for deletion.
A shift $s>k$ would certify $d>k$ and is already excluded by
the guard on $|L|$. For decision we may instead encode
$k'=\min\{k-s,r'\}$, where $r'$ is the final corank. This preserves
the answer since $0\le d-s\le r'$. We use this cap in the bit bounds.

Relabel the $n'$ columns. Standard form $[I_{n'-r'}\mid A]$
needs $(n'-r')r'$ field entries with implicit identity and
$(n'-r')n'$ in dense form. For quadratic sampling over a fixed
finite field this gives the cubic and quartic bit bounds, including
dimensions and budget. Recovery data stay outside the kernel.
For arbitrary fields we bound only operations, tests and dimensions.

On certified rejection return $([1\ 1\ 1],0)$ of deficit one
\cite[\S5]{Zhou}. Thus take the maximum of three and the
applicable column bound for decision, also in the next corollary. At $k=0$ any conflict rejects. With none, $B=L=\varnothing$,
$s=0$ and the sample is empty. If needed $([1],0)$ gives a nonempty
yes-instance. Fixed outputs guarantee only the decision.
A zero-row input of succinctly encoded width represents only loops.
Accept at once. Its unique maximum packing lists every label,
hence the explicit-input convention for witnesses.

\subheading{Preserving the packings themselves}
\begin{corollary}\label{cor:supports}
Over a fixed field of order $q$, in polynomial time one can certify
$d>k$ or return a minor with deficit $d-s$, raw budget $k-s$ and at
most $\binom{h_1(k)-s+q-1}{q}$ labels, for a known $0\le s\le k$.
For contraction with unchanged deficit and raw budget the bound is
$\binom{h_2(k)+q-1}{q}$. Both variants biject maximum packings
in polynomial time given the input.
\end{corollary}
\begin{proof}
Use one-copy deletion or two-copy contraction. In the residual
dual sample as above using all degree-$q$ monomials, at most
$\binom{r_0+q-1}{q}$. For linear forms $f,g$, the polynomials
\[
                f^{q-1}g,\qquad f(f^{q-1}-g^{q-1})
\]
have nonzero sets $S(f)\cap S(g)$ and $S(f)\sm S(g)$, respectively,
since $a^{q-1}=1$ for $a\ne0$. Each nonempty such set meets
the sample. The first test gives \eqref{eq:two} by separation.

Thus trace preserves and reflects disjointness and inclusion of
supports, including equality. Every sampled support is a trace
since $V$ spans, so minimal nonempty supports correspond. These
are the cocircuits, with inverse \eqref{eq:lift} since a sampled
cocircuit's exterior has rank $r_0-1$. Hence sampling bijects
packings of every size on the instance \emph{entering this step}.
The first reduction bijects the original maximum packings. For
$q=2$ this sample is quadratic.
\end{proof}

The degree-$q$ decision kernels use $O((k+1)^{q+1})$ bits with
implicit identity or $O((k+1)^{2q})$ densely. Sampling cannot
in general turn one-copy contraction into a bijection, even in
binary. In Example~\ref{ex:theta} for $m=3$ it preserves all
three residual maximum packings.

\subheading{An oracle alternative}
With an oracle, \eqref{eq:two} needs at most $2^{r_0}-1$ labels
in polynomial time. We specialize the ordered selection of
\cite[Lemma~3.1]{Wolff} to ordinary rank. See also
\cite[Lemma~5]{KNS} for two hyperplanes in positive rank without loops,
\cite[Proposition~3.1]{KO} for branching with three rank-deficient sets
and \cite[Theorems~9 and~18]{DDLL} for related covering bounds.

If $|E|<2^{r_0}$ keep everything. Otherwise accept $x$ in turn
if two flats missing it cover all earlier acceptances. Any pair
covering the sample then covers every rejection. Start both flats
at $\cl(\varnothing)$. Branch on adding an uncovered acceptance to
either flat and closing. Prune when either side spans $x$.
A witnessing pair guides a path. Each addition raises a rank,
so $2^{2r_0}(|E|+1)^{O(1)}$ time suffices, polynomial in this case.

In the ordered test each rank-$h$ flat contains at most $2^h-1$
acceptances. Loops are never accepted. At the last acceptance in the flat,
intersect it with the two witnessing flats. The resulting proper
subflats cover all earlier acceptances there. Induction gives
$1+2(2^{h-1}-1)$ as required. This bounds the size of the ground
set, with no bound on the oracle's encoding.

\subheading{Two limits on minors}

\begin{proposition}\label{prop:lower}
For each $k\ge1$ there is a cographic matroid of deficit $k$ on
$\binom{k+2}{2}$ elements with no proper minor of the same deficit.
There is also a binary example on $2^{k+1}-1$ elements with no
proper minor preserving both the deficit and the isomorphism type
of the full order of optimal families of the dual.
\end{proposition}
\begin{proof}
Put $r=k+1$. We give loopless $M$ of rank $r$ with
$\pi(M^*)=1$ and take $N=M^*$. A minor of $M$ of smaller rank
has dual deficit less than $k$, since every positive-rank matroid
has a cocircuit and rank zero gives deficit zero. A rank-preserving
minor can only be a restriction.

First let $M$ be the cycle matroid of $K_{r+1}$. Every two nonempty
cuts intersect, since the edges of either cut form a connected
spanning bipartite graph. A proper spanning restriction gives a
connected graph missing an edge $uv$. The stars of $u$ and $v$
are disjoint nonempty cuts and each contains a bond. The deficit
therefore drops.

Second let $M$ be the binary projective geometry of all nonzero
vectors in $\F_2^r$. Two proper flats contain together at most
$2(2^{r-1}-1)$ points, so the optimum has one class. Its possible
exteriors are all proper flats. A spanning restriction preserving
deficit still has optimum one. Its proper flats are traces of
proper flats, but omitting $e$ identifies the traces of $\varnothing$
and $\{e\}$. There are strictly fewer optima.
\end{proof}

In the first family, preserving the exact deficit by minors
requires $\Theta(k^2)$ columns. Full-row-rank matrices for these
packing matroids thus require $\Theta(k^4)$ entries in dense form
and $\Theta(k^3)$ with implicit identity. In the second at rank three,
quadratic sampling preserves both minimal and maximal optima by
the proofs of Corollary~\ref{cor:supports} and Lemma~\ref{lem:lift}.
It keeps at most six of seven points, so loses intermediate optima.

Over larger fields even maximum packing counts may change.
For ternary $M=U_{2,4}$ any three quadratic columns form a basis,
since a product of two linear forms separates each point of the
triple from the others. The four cocircuits become three, still
pairwise intersecting. Neither limitation bounds arbitrary decision
kernels.

\heading{Listing maximal optima}\label{sec:list}

\begin{theorem}\label{thm:list}
With an independence oracle on $n$ labels one can decide $d(N)\le k$
and, on success, return $d(N)$, a maximum packing and every maximal
element of $\Opt(N^*)$ as a labelled family. The time is
$2^{O(k\log(k+2))}(n+1)^{O(1)}$ and the list has at most
$(3k+1)^{3k}2^k$ entries. Without a budget both bounds hold
with $d(N)$ in place of $k$.
\end{theorem}
\begin{proof}
Cap $k$ at $R$. In binary use Lemma~\ref{lem:cover}, rejecting
if $b>2k$. In general search for a cover of size at most $2k$
at the \emph{supplied} budget in $O^*(4^k)$ time as in
\S\ref{sec:count}, rejecting on failure. In either case run
one-copy selection, rejecting if $|L|>k$.
By Proposition~\ref{prop:rank}(ii) deletion preserves the order,
leaving dual rank $h=b+|L|-s\le3k-s$ and budget $k-s$.

On this residual dual, with notation reset, take a basis $D$.
Guess the unused set $D_0$ and partition $D\sm D_0$ into nonempty
traces $D_1,\ldots,D_t$. Require $h-t\le k-s$.
Mark each position unused or by its part's first label. This gives
at most $(h+1)^h$ patterns, one at rank zero.

Start with the largest possible classes $C_j=E\sm\cl(D\sm D_j)$.
For $x\in C_i\cap C_j$, $i\ne j$, branch on excluding $x$ from
$C_i$ or $C_j$. Adjoin $x$ to the chosen exterior and close,
rejecting a child losing any required basis label.

Each exclusion drops $\sum_j\eta(C_j)$ by one since the exterior
gains one rank. Initially the sum is $\sum_j|D_j|=|D|-|D_0|$.
It stays at least $t$ in viable nodes. Reject an overlap at
sum $t$. Hence depth is at most $h-|D_0|-t\le k-s$, giving at most
$2^{k-s}$ leaves per pattern.

Disjoint classes give a valid leaf. Every family within budget
here can be followed to a leaf dominating it. Its true exteriors
contain the initial exteriors, at least one exclusion respects
them and closing preserves containment. That exclusion keeps
all classes nonempty, justifying the early rejection. Hence every
maximal optimum occurs.

Reject if no leaf survives. Otherwise keep the largest class
count, deduplicate and discard strictly dominated families.
Pairwise comparisons fit the time bound. With winning count $t$,
return $d(N)=s+h-t$, append the omitted groups to each surviving
family and shrink a copy of one for the packing. Without a budget
try from zero to first success.
\end{proof}

Even the explicit list can require this exponent. For $N=U_{1,2k+2}$
each class uses at least two labels and any pair works. The optimal families
are precisely the perfect pairings, of loss $k$. They are incomparable
and number
\[
                \frac{(2k+2)!}{2^{k+1}(k+1)!}
                     = 2^{\Theta(k\log(k+2))}.
\]

\subheading{Maximality with a different objective}\label{sec:budget}
Smaller class counts matter for maximality among \emph{all}
families of loss at most $k$. In Example~\ref{ex:theta}, take
one edge per path and put the remaining edges in a second class.
These $2^{m-1}$ pairs of complementary bonds have loss $m-1$.
They are maximal even without a budget, since all labels are used
and neither bond splits. Thus the optimum loss, here one, cannot
control the unrestricted list.

\begin{proposition}\label{prop:budget}
The time bound of Theorem~\ref{thm:list} in the supplied budget
also suffices to list the families maximal among those of loss
at most $k$.
\end{proposition}
\begin{proof}
Cap $k$ at $R$. Use Lemma~\ref{lem:cover}, returning the empty
list for $b>g(k)$. Take $2k+1$ disjoint layers of indices in $I$,
allowing empty layers. In each round grow a fresh
layer greedily from the remaining indices while $\rho$ increases,
then set it aside, as in the layering method of \cite[\S3.2]{Wolff}.
Each layer has size at most $b$. For their union $L$ keep
$Z=\cl(B)\cup X_L$ of rank at most $(2k+2)b$. Every omitted index
has zero marginal excess over every layer.

In a family of loss at most $k$ on $Z$ or on $E$ some layer is
entirely good, by the $2k$ count. On $Z$ this lets us append all
omitted groups using \eqref{eq:gain}, exactly as in
Proposition~\ref{prop:rank}. On $E$ every maximal such family
already contains them. Indeed one can insert an untouched omitted
group $G_i$. If a class $C$ meets it, the flat $F=E\sm C$ contains
the good layer's union. Over $F\sm G_i$ the entire group and
each of its members gain one rank by \eqref{eq:gain}. So if $F$
contained any member it would contain them all. Thus $G_i\subseteq C$.
If containment is strict, $F\cup G_i$ is flat by applying
\eqref{eq:gain} to $F$ and to $F\cup\{e\}$ for $e\in C\sm G_i$.
Splitting off $G_i$ then strictly increases $p$ in the weak order.

Appending preserves loss and order. Thus a maximal family has
maximal trace, since any improvement extends. Conversely improve
the extension of a maximal trace to a maximal full family. Its
trace is unchanged and the forced groups give equality.

On $Z$ mark at most $2k$ of $O(k^2)$ basis labels as exceptions.
Mark some unused and partition the rest, leaving nonexceptions
as singletons. This costs $(k+2)^{O(k)}$ choices. Run the same
overlap search and loss filter. Deduplicate and test dominance
across all counts on singletons and pairs.
\end{proof}

\newpage
\heading{Bonds and cycles}\label{sec:graphs}

For a simple graph $G$ with $v$ vertices, $m$ edges and $c(G)$
components including isolates, let $\gamma(G)$ and $\nu(G)$ be
the maximum numbers of edge-disjoint bonds and cycles. The cycle
matroid $M(G)$ has rank $v-c(G)$ and its cocircuits are the bonds.
Thus the respective deficits are
\[
 d_G=v-c(G)-\gamma(G),\qquad
 d_{\rm cyc}=m-v+c(G)-\nu(G).
\]
We count unordered families of labelled edge sets. For cut packing
see \cite{CPResa,CPR} and for network reliability
\cite{Col87,Col88}.
Shrinking each nonempty cut to a bond preserves packing size
\cite[\S1]{Zhou}. In fact every maximum cut packing consists of
bonds. A proper nonempty subcut would split off, leaving a nonempty
cut by symmetric difference. Parameterization by the number
of cuts requested is W[1]-hard \cite[Corollary~2.1]{BLW}.

Zhou \cite[Theorem~2, Lemma~8 and \S9]{Zhou} gives a
$2^{O(k)}$-vertex bond kernel and proves $\tau(G)\le4d_G$ for
the vertex-cover number on two-connected blocks of order at
least three. Enumeration through nine vertices suggested a factor
of two. For fixed $d_{\rm cyc}$, Harant, Rautenbach, Recht and
Regen \cite[Theorem~3 and discussion]{HRRR} give polynomial
recognition via finitely many reduced blocks and discuss constructing
all optima. See also \cite[\S2.2.1, Theorem~8 and p.~26]{Regen}.
Our polynomial factors are independent of the gap.

\begin{theorem}\label{thm:graphs}
On simple graphs the following bounds hold for kernels at budget
$k$. The bond kernels are connected and simple, the cycle kernels
simple without isolates.
\begin{center}
\upshape
\begin{tabular}{@{}ccccc@{}}
\hline
&\multicolumn{2}{c}{Bond vertices}&\multicolumn{2}{c}{Cycle edges}\\
$k$ & One copy & Two copies & One copy & Two copies\\
\hline
$0$ & $3$ & $3$ & $5$ & $5$\\
$1$ & $4$ & $5$ & $7$ & $10$\\
$\ge2$ & $3k+1$ & $4k+1$ & $9k-3$ & $12k-3$\\
\hline
\end{tabular}
\end{center}
Except on certified rejection, contraction in the packing matroid
preserves the deficit and raw budget and permits recovery of a
maximum packing, bijectively with two copies. One-copy deletion
also gives a bijection, subtracting $s$ from the deficit and raw
budget. For decision either budget may be capped at the final corank.

For either deficit $d$ one can find and count maximum packings
in $O^*(6.49^d)$ bit time and $O^*(2^{2.698d})$ bits of space,
or $O^*(20^d)$ time in polynomial space. For every
$\ell$-vertex-connected simple graph on at least $\ell+1$
vertices, $\ell\ge2$,
\[
                        \tau(G)\le\frac{\ell}{\ell-1}d_G .
\]
For each $\ell$ equality holds for arbitrarily large deficits.
\end{theorem}

For finding and counting apply Theorem~\ref{thm:count} directly
to $N=M(G)^*$ for bonds and $N=M(G)$ for cycles, using the
binary incidence matrix for $M(G)$.

\subheading{Minimum covers on depth-first bases}
Lemma~\ref{lem:cover} suffices for size. In both graph problems
we can even minimize on a particular basis. Take an undirected
depth-first forest. Each nontree edge has an ancestor--descendant
tree path \cite[Theorem~1]{Tarjan72}. For bonds take the tree
edges as dual basis, for cycles the nontree edges.

For bonds two tree positions conflict if some such path contains
both. Order them by decreasing depth of the child endpoint. All
later neighbours of a position are ancestors and lie together on
a path witnessing the highest neighbour. For cycles two nontree
positions conflict if their paths share a tree \emph{edge}. Order
the paths by decreasing depth of their highest edge. Every later
neighbour contains that edge. Ties in both orders are arbitrary.

Thus later neighbours form a clique. Keep the first remaining
position and remove its closed neighbourhood, repeating to exhaustion.
A maximum independent set omitting that position contains exactly
one neighbour, which can be exchanged for it. Hence this gives a
maximum independent set and its complement a minimum cover,
as in chordal graph algorithms \cite{Gavril72}.

In the cycle case replacing tree edges by their child endpoints
gives vertex intersections of directed paths in a rooted tree
\cite{Gavril75,MW}. For Sys{\l}o's fundamental cycle graphs and Tarjan's
independent-set algorithm for general edge intersections of tree
paths, see \cite[pp.~19--20]{GJ}.

\subheading{Returning simple graphs}
Use the two polynomial guards of \S\ref{sec:guards} with a binary
cover as above or from Lemma~\ref{lem:cover}. Write $H=(2+c)k$
for $c$ copies, taking $s=0$ for contraction and $c=1$ for deletion.
The dual rank $r_0$ is at most $H-s$. The raw budget $k-s$ may
be encoded as $\min\{k-s,r'\}$ for decision, using the corank $r'$
of the final packing matroid. Simplify the current dual by dropping loops
and keeping one representative per parallel class.
This preserves rank and the full order. Flats contain all loops and
respect parallel classes, so classes lift uniquely by expanding
representatives.

\step{Bonds}
Contraction in $N$ deletes graph edges and deletion contracts
them. Simplify the resulting cycle matroid, drop isolates and
identify one vertex per remaining component to a single vertex.
Use one vertex if edgeless. Cycles cannot cross the join. Thus
the connected simple graph represents the simplified cycle matroid
and has $r_0+1$ vertices. On rejection use $(K_3,0)$ of deficit one.

\step{Cycles}
Here the operations in $N$ act directly on graph edges.
Simplifying the dual contracts discarded edges in the graph,
erasing a loop when contracted. Set aside surviving loops, each
forced as a singleton cycle and contributing one to both packing
and cyclomatic numbers. Drop isolates. No bond has size one or
two by dual simplicity, since loop removal changes no cuts.

In a remaining component with $v$ vertices, $m$ edges and $p$
distinct adjacent pairs, leave one edge per pair and subdivide
each surplus edge once at a fresh vertex. This gives $2m-p$
simple edges at unchanged cyclomatic number $\beta=m-v+1$.
Every cycle takes both halves or neither. Suppression inverts the
map even for old two-edge cycles, preserving disjointness.

Form the simple graph of pairs of multiplicity at least two.
With $a$ components including isolates, its spanning forest
contributes at least $3(v-a)$ to $m+p$. For $a>1$ every component
cut has size at least three. At least $3a/2$ edges run between
components, each of multiplicity one, contributing at least $3a$
more. Thus
\[
        3\beta-(2m-p)=m+p-3(v-1)\ge0,
\]
with gap at least three if $a>1$.

For $a=1$ start with a doubled spanning tree. Gap zero is
impossible since every tree link would give a two-edge cut.
Gap one adds one copy on a tree pair, leaving only a triple on
two vertices, since every other link would still give a small cut.
It has $\beta=2$ and becomes five edges. Thus the total gap is
at least two except for empty output or one triple. On rejection
use $K_4$ minus an edge at budget zero. It has cyclomatic number
two and packs one cycle. Including rejection, the bounds so far
are $\max\{3,H-s+1\}$ vertices for bonds and
$\max\{5,3(H-s)-2\}$ edges for cycles, with $s=0$ on rejection.

\step{Uniform improvement for $k\ge2$}
We claim $3H-3$ edges for cycles, using $H$ \emph{before} the
shift. This holds if $\sum\beta<H$. Equality of $\sum\beta$ with
$H\ge6$ leaves no shift or set-aside loop. A total gap below
three would then require one component of gap two, since two
triples have total cyclomatic number four.

Gap two permits two extra copies on tree pairs, or one new
pair of multiplicity one. In the first case each tree pair needs
an extra copy, giving $\beta\le4$. In the second the new edge
must cross every fundamental tree cut. Thus the tree is a path
closed by that edge. The doubled links pack $v-1$ cycles, and
no more fit in $2v-1$ loopless edges. Hence $\beta=v$ and the
deficit is one. With no shift this gives original deficit one,
so $H=r_0=b+|L|\le 2+c\le4$ by the actual-deficit bounds, again
impossible. This proves the table.

To lift, reverse these operations, restoring set-aside loops and
expanding dual parallel classes before applying
Proposition~\ref{prop:rank}. Joining and subdividing return simple
graphs. We claim a minor only at the matroid reduction stage.

\subheading{A tree of vertex bags}
A \emph{tree-partition} \cite{Halin,Seese} divides the vertices
into nonempty bags indexed by a tree, with adjacent vertices
in equal or adjacent bags. Bags can be disconnected.
Tree-partition width minimizes maximum bag size. On connected graphs
we maximize the bag count \cite{GL}. Edenbrandt \cite{Edenbrandt}
proved the decision version, Maximum Quotient Tree, NP-complete.

\begin{lemma}\label{lem:bags}
For connected $G$ on at least one vertex the maximum number of bags
in a tree-partition is $\gamma(G)+1$.
\end{lemma}
\begin{proof}
We adapt the uncrossing and inclusion forest of Caprara, Panconesi
and Rizzi \cite[Lemma~2 and proof of Theorem~6, pp.~518--519]{CPResa}.
See also the earlier author manuscript linked in \cite{CPR},
p.~5, Lemma~2.5 and proof of Theorem~2.6.

Every tree edge gives a nonempty cut by connectedness, and each
graph edge crosses at most one. Conversely fix a vertex and take
a maximum cut packing minimizing the sum of sizes of the shores
avoiding it. If two shores $S,T$ intersect without containment,
replace them by $S\sm T$ and $T\sm S$. No edge joins the differences
or joins the intersection to the outside of the union, since it
would cross both old cuts. Thus the new cuts are disjoint with the
same union, and both are nonempty. The shore sum decreases.

The shores are therefore laminar. Adjoin $V(G)$ as root and give
each shore its least strict superset as parent. The bag at a node
is its set minus its children's sets. The bags partition $V(G)$
and the root contains the fixed vertex. An empty nonroot bag
would make every edge crossing its shore cross a child shore too.
The distance between the bags of the ends of an edge counts the
chosen cuts containing it, hence is at most one.
\end{proof}

\subheading{A direct search for one bond packing}
For each nonempty $C\subseteq V(G)$ inducing a connected subgraph,
let $\partial C$ be the vertices in $C$ with neighbours outside
$C$. Let $f(C)$ maximize the number of bags for $G[C]$ with a
designated root bag containing $\partial C$. Then
\begin{equation}\label{eq:dp}
 f(C)=1+
 \max_{\substack{\partial C\subseteq B\subseteq C\\ B\ne\varnothing}}
       \ \sum_{A\text{ component of }G[C\sm B]} f(A),
\end{equation}
where a component denotes its vertex set.

Attach each root for $A$ to $B$. Edges to $B$ end in that root
on the $A$ side, and components have no edges between them.
Conversely in any partition rooted at $B$ each component $A$
occupies a subtree below $B$ meeting a child of $B$, since $A$
is connected and has an edge to $B$. It has no neighbours outside
$C$ because $\partial C\subseteq B$. Intersecting the occupied
bags with $A$ therefore gives a feasible partition rooted at
that child. This counts each original nonroot bag at least once
over all $A$, even if a bag met several components.

Tabulate by increasing $|C|$, storing maximizers to recover the
cuts at $C=V(G)$. There are at most $3^v$ pairs $(C,B)$.
Use the polynomial binary cover and one-copy contraction without
budget tests. The connected output has $v\le b+|L|+1\le3d_G+1$. Thus the recurrence
and lifting find a maximum packing in $O^*(27^{d_G})$ time.
Uncrossing can change a packing, so this argument gives no count.

\subheading{A sharp cover bound on the original graph}
Let $G$ be $\ell$-vertex-connected, $\ell\ge2$, $v\ge\ell+1$.
A partition attaining Lemma~\ref{lem:bags} has at least two bags
and $d_G=\sum_B(|B|-1)$. With just two,
$\tau(G)\le v-1\le\ell(v-2)/(\ell-1)$.

With at least three bags, one vertex per leaf bag gives an
independent set. Each internal bag separates two others, so
has size at least $\ell$. With $a$ internal bags there are
$v-d_G-a$ leaves, giving
\[
          \tau(G)\le d_G+a,\qquad (\ell-1)a\le d_G .
\]
This proves the inequality in Theorem~\ref{thm:graphs}, applying
Zhou's separation observation \cite[Lemma~8]{Zhou} to a tree
representing a whole maximum packing.

Equality holds on $K_{\ell+1}$. For unbounded examples take a
path of $m\ge1$ disjoint $\ell$-cliques, joining consecutive cliques
completely. Give each clique two private nonadjacent vertices
adjacent to all its members and to no others. Deleting fewer than
$\ell$ vertices leaves every clique represented and the graph
connected. The independence number is $2m$, by considering each
clique with its two private vertices. Thus $\tau=m\ell$.
Using the cliques as bags and the private vertices as singleton
leaves gives $3m$ bags, so $d_G\le m(\ell-1)$. The bound just
proved forces equality.

\heading{Instances left by the earlier rules}\label{sec:rules}

Even on yes-instances, R1, R2 and H1 together can leave doubly
exponentially many labels, and the false-twin rule exponentially
many vertices. These examples concern the rules themselves,
independently of any outer size test in \cite{Zhou}.

\subheading{Binary profiles}
Rules R1 and R2 of \cite[\S2]{Zhou} delete a coloop of $N$ and
contract one member of a two-element cocircuit of $N$, respectively.
In a binary matrix of $M=N^*$ they correspond to a zero column
and equal nonzero columns.

To specify H1 \cite[Lemma~4]{Zhou}, take \emph{any} basis $D$ of
$M$ and write the columns in this basis. Row $x\in D$ has support
$G_x$, the fundamental circuit in $N$ at $E\sm D$. Let
$I\subseteq D$ be \emph{any} indices with disjoint row supports
and $F=D\sm I$. The profile at $x\in I$ is the multiset of
$F$-coordinate supports of the columns in $G_x\sm\{x\}$, with
the labels of $F$ fixed. H1 contracts a whole $G_x$ when its
profile has multiplicity strictly greater than $|F|$ in $I$.

\begin{proposition}\label{prop:sep}
For every integer $k\ge1$ there is a binary matroid $N$ of deficit
exactly $k$ on at least $k+2^{2^k-2}$ elements to which neither
R1 nor R2 applies and for which H1 fails for every $D,I$ above.
\end{proposition}
\begin{proof}
Put $H=\F_2^k$ and $Q=2^k$. From each translation orbit of subsets
of $H$ of size greater than $Q/2$ choose a representative $A_i$
containing zero. Write $m$ for the number of orbits. Exactly
$2^{Q-2}$ strict majorities contain zero, by complement symmetry
on the other $Q-1$ points. At most $|A_i|$ come from one orbit
since $0\in A_i+a$ requires $a\in A_i$.

Represent $M$ in $H\oplus\F_2^m$ by the $k$ core units of $H$
and $Q_i=e_i+A_i$ for $1\le i\le m$, using the new units $e_i$.
The columns are distinct, nonzero and include the unit basis
since $0\in A_i$. Thus R1 and R2 fail, and
$\sum_i|A_i|\ge 2^{Q-2}$ gives the size bound.

Each $Q_i$ is a fundamental cocircuit. A form vanishing on $H$
has support a union of groups. A form nonzero on $H$
meets every group since a strict majority sees both values of its
restriction. Moreover any two such forms have intersecting supports.
Equal restrictions are both nonzero on some core unit. Distinct
nonzero restrictions are independent over $\F_2$, so on the group
$e_i+H$ supplied by the orbit of $H$ all four pairs of values
occur, whatever the two private values.

Thus a packing consists of groups or has size at most one.
The $m\ge1$ groups attain the optimum, giving $d=k$. At $k=1$
the three columns give $N=U_{1,3}$, so other one-circuit packings
tie. Now fix any $D,I$ as above.
If $|I|\le1$, then $|F|\ge1$ and H1 fails. Otherwise the disjoint
rows are groups, so $|F|\ge k$. For each selected row $Q_i$ its
index $x=e_i+a_i$ is its only basis label. Each other $y\in Q_i$
has no further coordinate in $I$ by disjointness. Summing the
basis vectors named by its signature on $F$ therefore gives $y+x$.
Adjoining zero to all these sums recovers $A_i+a_i$. Equal profiles
would identify translates from distinct orbits. Every multiplicity
is one, precluding H1.
\end{proof}

In the unit basis the core covers all conflicts. Differences within
any group span $H$, so $\rho(S)=k$ for $S\ne\varnothing$.
One copy thus keeps at most $k$ groups for this cover.

\subheading{False twins}
Zhou \cite[Lemma~9]{Zhou} works block by block, deleting one of
a set of vertices with identical open neighbourhood $S$ when
their number exceeds $|S|$. For $k\ge1$ start with a clique
$K$ of size $k+1$. For each $S\subseteq K$ with $|S|\ge2$ add
$|S|$ vertices with neighbourhood $S$. The graph is two-connected,
since deleting one vertex leaves the clique connected and surviving
outside vertices attached. Each clique vertex has an outside
neighbour, while outside vertices have none. There is one block
and no surplus. Counting clique vertices via singletons gives
$\sum_{S\subseteq K}|S|=(k+1)2^k$ vertices.

The tree with one clique bag and all outside vertices as singleton
leaves is optimal. Indeed the clique occupies at most two adjacent
bags. If it is split, take clique vertices on opposite sides.
The two outside vertices adjacent precisely to this pair must
both lie in those two bags. Splitting therefore costs at least
two outside bags to gain one clique bag. Lemma~\ref{lem:bags}
gives $d_G=k$.

\step{Further questions}
Is there a binary decision kernel with $o(k^2)$ columns if
preserving the exact deficit is unnecessary? Can a polynomial-time
oracle algorithm find a conflict cover of size $2d$ or less on every
basis? Can polynomial space match the fastest bounds in
Theorem~\ref{thm:count}, or even $O^*(q^{3d})$ for $q=2,3$?

\newpage
\appendix
\heading{The general cover and the limit of parity}\label{app:cover}

Continue the proof of Lemma~\ref{lem:cover} using only (i). We
want to reach triples, where the odd procedure applies. In addition
to twice the remaining loss, allow a third of a unit for each
position beyond the first in a trace. Thus use
\[
 \Phi=2\delta+\tfrac13\sum_{T\in\mathcal T}(|T|-1)
      = (7\delta-u)/3,
\]
where $u$ positions are unused. Retiring $m$ positions touching
$r_S$ traces releases $2(m-r_S)+P/3$, with $P$ the sum of $|T|-1$
over those traces, using their \emph{full} sizes. Apply the following
rules to current projections, restarting at the first rule after
each retirement.

\step{Even or large}
Take any even incidence or any incidence of size at least seven
whole. Only $m=2\ell+1$ with $r_S=\ell+1$ could cost more than
$2(m-r_S)$. Then (i) forces one singleton intersection and
$\ell$ pairs covering all positions, so $P\ge\ell\ge3$.

\step{Five positions}
Only triples and five-element incidences remain. If there is a
five-element incidence $A$, choose one. If a crossing incidence
$H$ meets $A$ oddly, retire $S=A\cup H$ whole. With $2j$ fresh
positions, $j\ge1$, we have $r_S\le3+j$. Only equality needs
checking. On $A$ there is then a singleton and two pairs. The $j$
new traces on $H$ use at least $2j-1$ fresh positions. If one fresh
position were unused, the new traces would use exactly $2j-1$,
giving one singleton on $H$ and no fresh extension of an old trace
on $H$. The odd overlap with $A$ would meet an old trace just once
as well, contradicting (i). Thus all positions are used and
$P\ge m-r_S=2+j\ge3$.

If no crossing incidence meets $A$ oddly, retire $A$, omitting
one private position if possible. Only $r_S=3$, $P<3$ could leave
the full cost unpaid. Then the singleton and two pairs on $A$
are entire traces. A crossing incidence through the singleton
would meet $A$ evenly, cutting a pair in one position, again
contrary to (i). Hence a private position exists.

\step{Triples}
Use the odd procedure of \S\ref{sec:cover}. Its cost is at most
the remaining $2\delta\le\Phi$. Thus the total is at most the
initial $\Phi\le7d/3$, as claimed. If even removals alone leave
only triples, the binary procedure already gives $2d$ on that
execution, without a field promise.

\step{Why the binary rule needs a hypothesis}
Over $\F_3$ take ten unit columns $a,b,c,z,e,f,g,p,u,t$ in $M$
and add
\[
      a-b+c,\quad a+c-z,\quad e-f+p,\quad e-g+u,\quad
      a+b+z+e+f+g+t .
\]
Take forms with value one on the respective sets
$abz,c,efg,p,u,t$ of basis positions (strings denote sets) and
zero elsewhere on the basis. On the five additional columns
only the forms for $c,c,p,u,t$, respectively, are nonzero.
In particular the two triple sums vanish on the last column.
Thus the supports are disjoint, each containing a cocircuit.
Conversely the incidences $abc,efp,egu,abzefgt$ in order cover
all positions and introduce at most $2,2,1,1$ traces by (i).
Hence $\pi=6$ and $d=4$.

Start the binary rule with $abc$. The crossings meet
it in $ac$ and $ab$, leaving no private position. Take all three.
Then grow $efp$ by $egu$ and the projected $zefgt$, taking six
of the seven remaining positions. The cost $9$ exceeds $2d$.
This is a failure of a legal run. The long incidence alone forces
six positions, and taking its six positions other than $t$ suffices.
Over any field with more than two elements use coefficients
$1,\lambda,-1-\lambda$ on each of $abz,efg$ in the last column,
where $\lambda\ne0,-1$. The same cancellations and incidences
persist.

\newpage
\heading{Prescribed pivots and the cost of counting}\label{app:cost}

\subheading{Fewer free coordinates}
Fix a guess $A$ of the $g$ nonpivots in \S\ref{sec:recursive}.
At each remaining position $p$ choose exactly one $v\in K$
with $v_p=1$, zero at every other pivot and zero before $p$.
Call these candidates $K_p$. Write $v_A$ for restriction to $A$,
and $u^+$ for the extension of $u\in\F_q^A$ by ones at the pivots.
The number of packings for this guess with sum $u^+$ is
\[
 [z^{w(u)}x^{W(u^+)}]\!
 \sum_{a\preceq u}(-1)^{w(u)-w(a)}
 \prod_{p\notin A}\left(\sum_{\substack{v\in K_p\\v_A\preceq a}}
                         z^{w(v_A)}x^{W(v)}\right).
\]
Inversion and the $z$-test enforce exact use on $A$ as in
\eqref{eq:count}. All pivots already have exact use, so the
$x$-test again enforces disjointness. Every packing determines
its own pivot set, choice at each pivot and sum. We add over all
sums and all guesses at the winning size, with no factorial.
The empty product counts the empty packing at zero.

For each pivot try the $q^g$ free vectors, checking the prescribed
zeros and testing that the columns on which the form vanishes
have rank $h-1$. Form the inner
sums by the coordinate passes of \S\ref{sec:count} with addition.
Multiply pointwise and invert by subtraction. Degree caps $(g,n)$
suffice, and coefficients throughout have magnitude at most
$2^g q^{gh}$, allowing for at most $q^g$ candidates per pivot
and $2^g$ terms in an inversion. Block sorting again costs
polynomial overhead per record.

For recovery keep the analogous counts for prefixes of the pivot
list. Use the same candidates and fill \emph{later} pivots with
zeros in the target sum for each prefix. To undo the last choice
scan positive preceding sums. Test the difference of the two
extended sums for membership in $K_p$ and disjointness of its
support from that of the preceding sum. Some choice works, and
every packing at the chosen entry fits. Thus a polynomial number
of tables or scans suffices per guess, proving \eqref{eq:pivotcost}.

For polynomial space stream the outputs. For each $a\preceq u$
recompute the pivot sums separately over $v_A\preceq a$.
A chain $v_A\preceq a\preceq u$ has $1+3(q-1)$ possibilities
per coordinate, given by the first nonzero entry and its value
or by all zeros. Time per guess is $O^*(Q^g)$ including one
predecessor stream per backward step.

\subheading{Work at a branch}
Fix the time base $C$ in Theorem~\ref{thm:count}. Between branches
there are at most $n+1$ preprocessing rounds on an input of $n$
labels. Their total cost at starting budget $k$ is
$O^*(3^{10k/9})\subseteq O^*(4^k)$. We use the actual remaining
budget, again denoted by $k$, at a branch or direct leaf.

Let $P(z)=\sum_S z^{|S|}$ over the independent sets of the
stabilized conflict graph. For $z\ge0$ and $k>0$,
\begin{equation}\label{eq:independence}
                    P(z)\le (1+hz/k)^k .
\end{equation}
For bounds on each coefficient apply Zykov's clique theorem
\cite[Theorem~15, p.~185, (43)]{Zykov} to the complement (see also
\cite[Theorem~3.2]{CR}). We prove \eqref{eq:independence} by
transferring weights as in the quadratic case of Motzkin
and Straus \cite[proof of Theorem~1]{MS}.
Give each vertex weight $z$ and sum the products over independent
sets. For adjacent vertices of positive weight no term uses both.
Moving their combined weight to the one with larger linear
coefficient cannot decrease the sum. Iterate to independent
positive support. By \eqref{eq:stable} we can pad its weights
with zeros to $k$ entries. The sum now factors, so AM--GM gives
\eqref{eq:independence}. In particular $P(1)\le4^k$, paying
for all prefixes of the increasing lists.

Put $y=t/k\in(a,1]$ and
\[
 B(y)=\frac{2+y}{y(1-y)^{(1-y)/y}},\qquad B(1)=3.
\]
For $y<1$ take $z=y/((2+y)(1-y))$. If $C\ge B(y)$ then
$Cz\ge(1-y)^{-1/y}>1$. By \eqref{eq:stable} and $h=(2+y)k$,
\[
 \sum_{\rm children} C^{k-r_S}
 \le C^k(Cz)^{-t}P(z)
 \le C^k\bigl(B(y)/C\bigr)^{yk}\le C^k .
\]
At $y=1$ divide \eqref{eq:independence} by $z^k$ and let
$z\to\infty$. There are at most $3^k$ sets of size $k$, each
child having budget zero. Since
$(\log B)'(y)=1/(2+y)+\log(1-y)/y^2<0$, it suffices to check
$C\ge B(a)$.

\subheading{The constants and total cost}
For $q=2,3$ we need $B(a),q^{2+a}\le C$ for branching and the
full table respectively. For $(q,A,H,C)=(2,349,500,649/100)$
and $(3,19,50,1367/100)$, $a=A/H$. Direct integer comparison
after clearing denominators gives
\[
 (2H+A)^A H^{H-A}< C^A A^A(H-A)^{H-A},
 \qquad q^{2H+A}<C^H.
\]
These are the desired inequalities raised to powers $A,H$.

For the pivot method let $b=q\ge4$ or $b=Q\ge4$ for streaming,
so $a=11/(8b)$ and $C=4b+4$. The logarithm series gives
\[
 \log\frac{a B(a)}{2}
 =\log(1+a/2)+1-\sum_{j\ge1}\frac{a^j}{j(j+1)}
 \le1,\qquad B(a)\le2e/a<4b .
\]
For direct leaves take $x=1/(b(1+a))<1$. Then
\[
 \sum_{g=0}^{\min(k,h)}\binom hg b^g
 \le x^{-k}(1+bx)^h\le \bigl(b f(2+a)\bigr)^k,
 \qquad f(v)=\frac{v^v}{(v-1)^{v-1}} .
\]
For $v>1$, strict Cauchy--Schwarz on $\int_{v-1}^v du/u$
gives $\log^2(v/(v-1))<1/(v(v-1))$, so $f''<0$. Its tangent
at two gives $b f(2+a)\le4b+(11/2)\log 2<4b+4$.
Here $e<11/4$ and $\log 2<7/10$ suffice. Even without recursion,
using \eqref{eq:residual} and trying $g$ from zero through first
success at $d-s$ costs $O^*((27q/4)^d)$ time and $O^*(q^d)$ space
by the same estimate with $k=d$ and $x=1/(2q)$.

Group restarts into the node that started them. At each branching
depth the sum of $C^k$ over nodes including failures is at most its
root value. Depth is at most $n$. A fixed polynomial per unit of
this bound suffices. Each label can record its class minimum or
zero, giving at most $(n+1)^n$ packings. At most $2^h$ terms of
absolute weight at most $2^h$ in \eqref{eq:sieve} still give
polynomial bit length. Depth-first traversal adds only polynomial
space to one active leaf, with $q^h\le q^{(2+a)k}$ full-table
records, at most $q^k$ per pivot table or polynomial space for
streaming. Trying budgets through $d$ gives the claimed bounds,
with $4Q+4=12q-4$ for streaming.

\medskip
\marks\sectiontitles{References}


\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{1pt}
\bibitem{AD}
M.~Aigner and T.~A.~Dowling,
Matching theory for combinatorial geometries,
\emph{Trans. Amer. Math. Soc.} \textbf{158} (1971), 231--245.
\doi{10.1090/S0002-9947-1971-0286689-5}.

\bibitem{BLW}
M.~Bergner, M.~E.~L\"ubbecke and J.~T.~Witt,
A branch-price-and-cut algorithm for packing cuts in undirected graphs,
\emph{ACM J. Exp. Algorithmics} \textbf{21} (2016), Art.~1.2, 16~pp.
\doi{10.1145/2851492}.

\bibitem{BHKK}
A.~Bj\"orklund, T.~Husfeldt, P.~Kaski and M.~Koivisto,
Fourier meets M\"obius: fast subset convolution,
in \emph{Proc. STOC 2007}, 67--74.
\doi{10.1145/1250790.1250801}. \ax{cs/0611101v1}.

\bibitem{BHK}
A.~Bj\"orklund, T.~Husfeldt and M.~Koivisto,
Set partitioning via inclusion-exclusion,
\emph{SIAM J. Comput.} \textbf{39} (2009), 546--563.
\doi{10.1137/070683933}.

\bibitem{CPResa}
A.~Caprara, A.~Panconesi and R.~Rizzi,
Packing cycles and cuts in undirected graphs,
in \emph{Proc. ESA 2001}, LNCS \textbf{2161}, 512--523. \doi{10.1007/3-540-44676-1_43}.

\bibitem{CPR}
A.~Caprara, A.~Panconesi and R.~Rizzi,
Packing cuts in undirected graphs,
\emph{Networks} \textbf{44} (2004), 1--11. \doi{10.1002/net.20008}.
\href{https://web.archive.org/web/20180721194431id_/http://www.or.deis.unibo.it/alberto/cut_fin.ps}{Earlier author manuscript}.

\bibitem{Col87}
C.~J.~Colbourn,
\emph{The Combinatorics of Network Reliability},
Oxford Univ. Press, 1987.

\bibitem{Col88}
C.~J.~Colbourn,
Edge-packing of graphs and network reliability,
\emph{Discrete Math.} \textbf{72} (1988), 49--61.
\doi{10.1016/0012-365X(88)90193-8}.

\bibitem{CR}
J.~Cutler and A.~J.~Radcliffe,
Extremal problems for independent set enumeration,
\emph{Electron. J. Combin.} \textbf{18} (2011), P169.
\doi{10.37236/656}.

\bibitem{DDLL}
H.~Dao, M.~Dhar, I.~\L aba and B.~Lund,
Covering points with planes, \ax{2502.08945v1}.

\bibitem{DF}
M.~Deza and P.~Frankl,
A Helly type theorem for hypersurfaces,
\emph{J. Combin. Theory Ser. A} \textbf{45} (1987), 27--30.
\doi{10.1016/0097-3165(87)90043-4}.

\bibitem{Edenbrandt}
A.~Edenbrandt, Quotient tree partitioning of undirected graphs,
\href{https://hdl.handle.net/1813/6491}{Cornell TR~84-654} (1984),
Definition~2.1 and Theorem~2.1, pp.~1--2.
\emph{BIT} \textbf{26} (1986), 148--155. \doi{10.1007/BF01933740}.

\bibitem{Edmonds65}
J.~Edmonds,
Minimum partition of a matroid into independent subsets,
\emph{J. Res. Nat. Bur. Standards Sect. B} \textbf{69B} (1965), 67--72.
\doi{10.6028/jres.069B.004}.

\bibitem{Edmonds70}
J.~Edmonds,
Submodular functions, matroids, and certain polyhedra,
in \emph{Combinatorial Structures and Their Applications},
1970, 69--87. \href{https://doi.org/10.1007/3-540-36478-1_2}{2003 reprint}.

\bibitem{EF}
J.~Edmonds and D.~R.~Fulkerson,
Transversals and matroid partition,
\emph{J. Res. Nat. Bur. Standards Sect. B} \textbf{69B} (1965), 147--153.
\doi{10.6028/jres.069B.016}.

\bibitem{Gavril72}
F.~Gavril,
Algorithms for minimum coloring, maximum clique, minimum covering
by cliques, and maximum independent set of a chordal graph,
\emph{SIAM J. Comput.} \textbf{1} (1972), 180--187.
\doi{10.1137/0201013}.

\bibitem{Gavril75}
F.~Gavril,
A recognition algorithm for the intersection graphs of directed
paths in directed trees,
\emph{Discrete Math.} \textbf{13} (1975), 237--249.
\doi{10.1016/0012-365X(75)90021-7}.

\bibitem{GL}
A.~George and J.~W.~H.~Liu,
An automatic partitioning and solution scheme for solving large sparse
positive definite systems of linear algebraic equations,
\href{https://cs.uwaterloo.ca/research/tr/1975/CS-75-17.pdf}{Waterloo CS-75-17}
(1975), pp.~10, 15. See also Algorithms for matrix partitioning and the
numerical solution of finite element systems,
\emph{SIAM J. Numer. Anal.} \textbf{15} (1978), 297--327.
\doi{10.1137/0715021}.

\bibitem{GJ}
M.~C.~Golumbic and R.~E.~Jamison,
The edge intersection graphs of paths in a tree,
\emph{J. Combin. Theory Ser. B} \textbf{38} (1985), 8--22.
\doi{10.1016/0095-8956(85)90088-7}.

\bibitem{Halin}
R.~Halin, Tree-partitions of infinite graphs,
\emph{Discrete Math.} \textbf{97} (1991), 203--217.
\doi{10.1016/0012-365X(91)90436-6}.

\bibitem{HRRR}
J.~Harant, D.~Rautenbach, P.~Recht and F.~Regen,
Packing edge-disjoint cycles in graphs and the cyclomatic number,
\emph{Discrete Math.} \textbf{310} (2010), 1456--1462.
\doi{10.1016/j.disc.2009.07.017}.

\bibitem{KO}
T.~Korhonen and S.-i.~Oum,
Branch-width of connectivity functions is fixed-parameter tractable,
\ax{2601.04756v2}.

\bibitem{KNS}
M.~Kundu, S.~Nandi and S.~Saurabh,
When elements fail: weighted fault-tolerant matroid bases,
\ax{2611.16333v1}.

\bibitem{Lawler}
E.~L.~Lawler,
Matroid intersection algorithms,
\emph{Math. Programming} \textbf{9} (1975), 31--56.
\doi{10.1007/BF01681329}.

\bibitem{MW}
C.~L.~Monma and V.~K.~Wei,
Intersection graphs of paths in a tree,
\emph{J. Combin. Theory Ser. B} \textbf{41} (1986), 141--181.
\doi{10.1016/0095-8956(86)90042-0}.

\bibitem{MM}
J.~W.~Moon and L.~Moser, On cliques in graphs,
\emph{Israel J. Math.} \textbf{3} (1965), 23--28.
\doi{10.1007/BF02760024}.

\bibitem{MS}
T.~S.~Motzkin and E.~G.~Straus,
Maxima for graphs and a new proof of a theorem of Tur\'an,
\emph{Canad. J. Math.} \textbf{17} (1965), 533--540.
\doi{10.4153/CJM-1965-053-6}.

\bibitem{Oxley}
J.~G.~Oxley,
Colouring, packing and the critical problem,
\emph{Quart. J. Math. Oxford Ser.} (2) \textbf{29} (1978), 11--22.
\doi{10.1093/qmath/29.1.11}.

\bibitem{Rado}
R.~Rado,
A theorem on independence relations,
\emph{Quart. J. Math. Oxford Ser.} \textbf{13} (1942), 83--89.
\doi{10.1093/qmath/os-13.1.83}.

\bibitem{Regen}
F.~Regen,
\emph{On Cycles and Independence in Graphs},
\href{https://d-nb.info/1016367783/34}{doctoral dissertation},
Technische Universit\"at Ilmenau, 2010.

\bibitem{Schrijver}
A.~Schrijver,
\emph{Combinatorial Optimization: Polyhedra and Efficiency},
Algorithms and Combinatorics \textbf{24}, Springer, Berlin, 2003, Chs.~41--42.

\bibitem{Seese}
D.~Seese, Tree-partite graphs and the complexity of algorithms,
in \emph{Proc. FCT 1985}, LNCS \textbf{199}, 412--421.
\doi{10.1007/BFb0028825}.

\bibitem{Seymour}
P.~D.~Seymour,
Packing and covering with matroid circuits,
\emph{J. Combin. Theory Ser. B} \textbf{28} (1980), 237--242.
\doi{10.1016/0095-8956(80)90067-2}.

\bibitem{Tarjan72}
R.~Tarjan, Depth-first search and linear graph algorithms,
\emph{SIAM J. Comput.} \textbf{1} (1972), 146--160.
\doi{10.1137/0201010}.

\bibitem{Wahlstrom}
M.~Wahlstr\"om,
Representative set statements for delta-matroids and the Mader delta-matroid,
in \emph{Proc. SODA 2024}, 780--810.
\doi{10.1137/1.9781611977912.31}. \ax{2306.03605v2}.

\bibitem{Wolff}
L.~Wolff,
Computing contraction$^*$-depth with an independence oracle,
\href{https://hexagonmath.org/pdf/2612.06121v1}{preprint 2612.06121v1}.

\bibitem{Zhou}
R.~Zhou,
Packing circuits below the corank: a kernel for binary matroids and
edge-disjoint bond packing, v1.0.0, 25 September 2026,
\doi{10.5281/zenodo.22952618}.
\href{https://github.com/zhourong-bot/binary-matroid-circuit-packing/blob/e6ba9e4ebb1c05eafbcf1422c69586ec965e97e0/paper/main.tex}{Revision~\texttt{e6ba9e4}}.

\bibitem{Zykov}
A.~A.~Zykov,
\href{https://m.mathnet.ru/eng/sm5974}{On some properties of linear complexes}
(Russian), \emph{Mat. Sb. (N.S.)} \textbf{24(66)} (1949), 163--188.
\end{thebibliography}
\end{document}